\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Gaussian fluctuations of the random Frobenius number},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\mathcal G}
\newcommand{\T}{\mathcal T}
\newcommand{\Iset}{\mathcal I}
\newcommand{\V}{\mathcal V}
\newcommand{\Op}{O_{\Prob}}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Var}{Var}

\title{Gaussian fluctuations of the random Frobenius number}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Select each positive integer independently with probability \(p\).
Let \(F_p\) be the largest nonnegative integer missing from the set of
finite sums of selected integers, with repetitions allowed, and put
\(F_p=-1\) if there are no gaps. Write \(L=\log(1/p)\). We prove that
\((pF_p-3L^2/(2\pi^2))/L^{3/2}\) converges in distribution to a centered
normal law with variance \(54\zeta(3)/\pi^6\) as \(p\downarrow0\).
More precisely, for \(t=\pi^2p/(3L)\), the sum of \(tF_p\) and the
logarithm of the partition generating function of the selected integers
at \(e^{-t}\) is \(L+O_{\mathbb P}(\log L)\).
The proof counts representations in a short interval of weighted cost
before revealing their residues modulo the least selected integer.
Geometric multiplicities control both the number of representations and
the frequency of collisions for composite moduli.
\end{abstract}


\section{Introduction}

A numerical semigroup is an additive submonoid of \(\Z_{\ge 0}\) with
finite complement. Its largest gap, the Frobenius number, marks the point
beyond which every integer is representable. We study how this point
varies when the generators are sampled independently.

Let \(0<p<1\), let \((I_a)_{a\ge 1}\) be independent Bernoulli random
variables of mean \(p\), and put
\[
 A_p=\{a\ge 1:I_a=1\},\qquad
 S_p=\{a_1+\cdots+a_k:k\ge 0,\ a_i\in A_p\}.
\]
Repetitions are allowed and the empty sum is zero. Write \(F_p\) for the
largest element of \(\Z_{\ge 0}\setminus S_p\), with \(F_p=-1\) if this
set is empty and \(F_p=+\infty\) if it is unbounded. Set
\[
 L=\log(1/p),\qquad b=\frac{\pi^2}{3},\qquad t=\frac{bp}{L},
 \qquad h(x)=-\log(1-e^{-x})\quad (x>0).
\]
Our approximation uses the random variable
\[
 H=\sum_{a\ge 1} I_a h(ta)
   =\log\prod_{a\in A_p}(1-e^{-ta})^{-1}.
\]
All logarithms are natural. Limits are taken as \(p\downarrow0\), and
\(\Op(u)\) denotes a quantity whose ratio to \(u>0\) is bounded in
probability. An event holds with high probability if its probability
tends to one.

\begin{theorem}\label{thm:main}
For every \(p\in(0,1)\), the Frobenius number \(F_p\) is finite almost
surely. As \(p\downarrow0\),
\begin{equation}\label{eq:approx}
 tF_p=L-H+\Op(\log L).
\end{equation}
Consequently,
\begin{equation}\label{eq:clt}
 \frac{pF_p-3L^2/(2\pi^2)}{L^{3/2}}
 \quad\xrightarrow{\ d\ }\quad
 \mathcal N\!\left(0,\frac{54\zeta(3)}{\pi^6}\right),
\end{equation}
where \(\zeta(s)=\sum_{n\ge1}n^{-s}\) for \(s>1\).
\end{theorem}

De Loera, O'Neill and Wilburne~\cite{DOW} introduced the model in which
the generators are sampled from a finite interval. In the infinite
model, Bogart and Morales~\cite{BM} used sumsets modulo a prime generator
to bound the expected Frobenius number. Kravitz, Morales and
Schildkraut~\cite[Theorem~1.1]{KMS} proved that with high probability
\(F_p\) lies between two positive constant multiples of \(p^{-1}L^2\).
They asked for the scales of concentration and limiting distributions of
several semigroup invariants~\cite[Section~4, question~(1)]{KMS}.
Bitonti and Kravitz~\cite[Section~5.3]{BK}, in their study of
higher-dimensional gap sets, also singled out the difficulty of
determining the leading constant in dimension one. Theorem~\ref{thm:main}
gives \(pF_p/L^2\to 3/(2\pi^2)\) in probability and answers the
fluctuation question for the Frobenius number. Section and result
numbers for papers with both published and preprint versions refer to the
arXiv versions listed in the bibliography.

\subsection*{From representation counts to residues}

Give an integer \(n\) the scaled cost \(tn\) and specify a representation
by the multiplicity of each generator. The product \(e^H\) counts these
representations with weight \(e^{-tn}\), so at most \(e^{H+B}\) of
them have cost at most \(B\). To prove \(tF_p\le B\), it suffices to
find one such representation
in each residue class modulo \(m=\min A_p\). Since \(\log m=L+\Op(1)\),
the necessary condition \(e^{H+B}\ge m\) gives the threshold
\(B=\log m-H=L-H+\Op(1)\). We prove that an additional
\(\Op(\log L)\) in cost suffices.

Two features of the product explain the precision of this estimate.
First, under the probability law proportional to the weights, the
multiplicities of the generators are independent geometric variables.
The mean cost under this law is
\[
 M=\sum_{a\ge1} I_a g(ta),\qquad g(x)=\frac{x}{e^x-1}.
\]
The integrals of \(h\) and \(g\) both equal \(\pi^2/6\). Thus the choice
of \(t\) makes the typical values of \(H\) and \(M\) both \(L/2\),
placing the target \(L-H\) within \(\Op(\sqrt L)\) of the mean cost.
In Section~\ref{sec:vectors} we use a normal approximation to count
vectors in a cost interval of length \(2\log L\).

Second, two independently sampled multiplicity vectors typically differ
by one in some coordinate. Such a difference gives the same collision
probability as two independent uniform residues, even when \(m\) is
composite. We implement this observation using the blocks of length \(m\)
from the proof of~\cite[Proposition~3.3]{KMS}. In
Section~\ref{sec:blocks} we round the costs up to block endpoints so
that we can choose the vectors before revealing the residues.
We allow all nonnegative multiplicities in place of the binary
coefficients used for subset sums in~\cite{KMS}. Related uses of
geometric variables and greatest common divisors occur in the study of
random Cayley graphs by Hermon and Olesker-Taylor~\cite[Lemma~2.10 and
p.~21]{HOT}. Here the costs vary with the block and the same
random set of generators determines both the costs and the modulus.
In Section~\ref{sec:residues} we bound the number of missing classes
by counting collisions and then use reserved generators to cover them.

\section{The lower bound and the random generating function}
\label{sec:lower}

The minimum \(m\) exists almost surely, since
\(\Prob(m>n)=(1-p)^n\) for \(n\ge 0\). In particular \(\E(pm)=1\),
and \(pm\) converges in distribution to an exponential variable of mean
one, justifying the estimate for \(\log m\) above. Given \(m\), all the
indicators strictly above \(m\) remain independent Bernoulli variables of
mean \(p\). Each residue class modulo \(m\) contains a selected integer
almost surely, since the probability of missing the first \(k\)
candidates above \(m\) is \((1-p)^k\).

Whenever every class has a representative in \(S_p\) of cost at most
\(B\), any integer of cost greater than \(B\) is obtained from its
representative by adding copies of \(m\). This proves almost sure
finiteness and gives the implication
\begin{equation}\label{eq:cover}
 \{n\bmod m:n\in S_p,\ tn\le B\}=\Z/m\Z
 \quad\Longrightarrow\quad tF_p\le B.
\end{equation}

For fixed \(p\), exponential decay gives \(\sum_{a\ge1}h(ta)<\infty\).
Expand the product defining \(e^H\) first over finite sets and then take
increasing limits. Every integer greater than \(F_p\) has at least one
representation, including zero when \(F_p=-1\). Hence
\[
 e^H\ge \sum_{n\ge F_p+1}e^{-tn}
       =\frac{e^{-t(F_p+1)}}{1-e^{-t}}.
\]
Taking logarithms yields the deterministic lower bound
\begin{equation}\label{eq:lower}
 tF_p\ge h(t)-H-t=L-H+\log L-\log b+O(t).
\end{equation}

\subsection{A normal approximation on short intervals}

We use the Berry--Esseen inequality for independent, possibly
nonidentically distributed summands~\cite[Chapter~V]{Petrov}.
For a finite sum \(W=\sum_i X_i\) of independent real random variables,
put \(\mu=\E W\), \(\sigma^2=\Var W>0\) and
\(\rho=\sum_i\E|X_i-\E X_i|^3\). With \(\Phi\) the standard normal
distribution function and \(C_{\rm BE}\) an absolute constant, the inequality is
\begin{equation}\label{eq:be}
 \sup_{z\in\mathbb R}
 \left|\Prob\{W\le\mu+\sigma z\}-\Phi(z)\right|
 \le C_{\rm BE}\rho/\sigma^3.
\end{equation}

\begin{lemma}\label{lem:interval}
Fix \(0<c<C\) and \(K>0\). Suppose
\begin{equation}\label{eq:moments}
 cL\le \sigma^2\le CL,\qquad \rho\le CL.
\end{equation}
For all sufficiently large \(L\), uniformly over such sums and all
\(|y-\mu|\le K\sqrt L\),
\[
 \Prob\{|W-y|\le\log L\}\ge L^{-1}.
\]
\end{lemma}

\begin{proof}
Put \(q=\log L\). Both \((y\pm q-\mu)/\sigma\) belong to
\([-(K+1)/\sqrt c,(K+1)/\sqrt c]\) for large \(L\).
Let \(\lambda>0\) be the minimum of the standard normal density on this
interval. Applying~\eqref{eq:be} at the two endpoints gives
\[
 \Prob\{y-q<W\le y+q\}
 \ge \frac{2\lambda q}{\sqrt{CL}}
       -\frac{2C_{\rm BE} C}{c^{3/2}\sqrt L}.
\]
The right-hand side exceeds \(L^{-1}\) for large \(L\). The half-open
interval in this argument accommodates atoms at either endpoint.
\end{proof}

\subsection{Fluctuations of the logarithm of the product}

\begin{lemma}\label{lem:sums}
We have
\begin{equation}\label{eq:sums}
 \frac{H-L/2}{\sqrt L}\ \xrightarrow{\ d\ }\
 \mathcal N\!\left(0,\frac{2\zeta(3)}{b}\right),
 \qquad M=\frac L2+\Op(\sqrt L).
\end{equation}
\end{lemma}

\begin{proof}
Both \(h\) and \(g\) are positive and decreasing on \((0,\infty)\),
as follows for \(g\) from \(1-e^{-x}<x\). Near zero,
\(h(x)=\log(1/x)+O(x)\) and \(g(x)\le1\). At infinity,
\(h(x)=O(e^{-x})\) and \(g(x)=O(xe^{-x})\). All positive integer powers
of these functions are therefore integrable. Expanding \(h\) and \(g\)
in the series \(\sum_{n\ge1}e^{-nx}/n\) and
\(\sum_{n\ge1}xe^{-nx}\), respectively, and integrating term by term gives
\[
 \int_0^\infty h(x)\,dx=\int_0^\infty g(x)\,dx
 =\sum_{n\ge1}\frac{1}{n^2}=\frac{\pi^2}{6}.
\]
The substitution \(u=1-e^{-x}\) gives
\[
 \int_0^\infty h(x)^2\,dx
 =\int_0^1\frac{\log^2 u}{1-u}\,du
 =\sum_{n\ge1}\int_0^1 u^{n-1}\log^2 u\,du=2\zeta(3).
\]

For any nonnegative decreasing integrable function \(f\), comparison
with rectangles yields
\begin{equation}\label{eq:rectangle}
 0\le \int_0^\infty f(x)\,dx-t\sum_{a\ge1}f(ta)
 \le\int_0^t f(x)\,dx.
\end{equation}
For \(f=h^j\), \(1\le j\le3\), the last integral is
\(O(t(1+|\log t|^j))\), by substituting \(x=tu\).
Since \(p/t=L/b\), independence gives
\begin{align*}
 \E H&=L/2+O\bigl(p(1+|\log t|)\bigr),&
 \Var H&=p(1-p)\sum_{a\ge1}h(ta)^2
            \sim \frac{2\zeta(3)}{b}L,\\
 \E M&=L/2+O(p),&
 \Var M&\le p\sum_{a\ge1}g(ta)^2=O(L).
\end{align*}
The sums have summable deterministic majorants for fixed \(p\), so the
moment identities follow from the finite ones. Chebyshev's inequality
proves the assertion for \(M\).

Truncate \(H\) at \(a=\lceil L/t\rceil\). Integral comparison bounds
the mean and variance of the discarded tail by \(O(Le^{-L})\) and
\(O(Le^{-2L})\), respectively. Since
\(\E|I_a-p|^3\le\E|I_a-p|^2\le p\), the sum of third absolute centered
moments of the retained terms is at most \(p\sum_{a\ge1}h(ta)^3=O(L)\).
Equation~\eqref{eq:be} now gives a standard normal limit for the
standardized truncated sum. Restoring the tail and using the estimates
for \(\E H\) and \(\Var H\) proves~\eqref{eq:sums}.
\end{proof}

\section{Choosing the generators before revealing their residues}
\label{sec:blocks}

For the rest of the proof put \(q=\log L\) and take \(L\) sufficiently
large. We first restrict attention to
\[
 \mathcal E=\{1/q\le pm\le q\}.
\]
A union bound gives \(\Prob(pm<1/q)\le 1/q\), and the geometric tail
gives \(\Prob(pm>q)\le e^{-q+p}\). On \(\mathcal E\) set
\[
 d=tm,\qquad J=\lceil 4q/d\rceil,\qquad
 B_j=\{jm+1,\ldots,(j+1)m\}\quad(1\le j<J).
\]
In particular,
\begin{equation}\label{eq:d}
 \frac{b}{Lq}\le d\le\frac{bq}{L},\qquad 4q\le Jd<4q+d.
\end{equation}

Given \(m\), reveal just the counts \(k_j=|A_p\cap B_j|\).
In each block assign the labels \(1,\ldots,k_j\) to the selected
integers in uniformly random order, independently across blocks.
The assignments remain hidden. Denote by \(\G\) the information given by
\(m\) and the counts. The index set and rounded costs
\[
 \Iset_0=\{(j,\ell):1\le j<J,\ 1\le\ell\le k_j\},
 \qquad x_{(j,\ell)}=(j+1)d
\]
are \(\G\)-measurable. If \(a_i\) is the selected integer carrying
index \(i\), then \(ta_i\le x_i\). Outside \(\mathcal E\) we use no
blocks and take \(\Iset_0=\varnothing\).

Reserve \(r=\lceil4q\rceil\) indices with \(1\le x_i\le2\), taking the
first \(r\) in lexicographic order. Let \(\Iset\) consist of all remaining
indices. If there are too few indices to reserve, declare failure and put
\(\Iset=\varnothing\). Define
\[
 H_*=\sum_{i\in\Iset} h(x_i),\qquad
 M_*=\sum_{i\in\Iset} g(x_i).
\]
Both sums are known given \(\G\). Each reserved generator can be used
once at a total cost of at most \(2r\) for all of them.

\begin{lemma}\label{lem:blocks}
Let \(\T\) be the event that \(\mathcal E\) holds, the reservation
succeeds, and
\begin{equation}\label{eq:typical}
 |\Iset_0|\le L^2,\qquad
 |\{i\in\Iset:1\le x_i\le2\}|\ge \frac{L}{3b},\qquad
 \sum_{i\in\Iset}e^{-x_i/2}\le\frac{3L}{b}.
\end{equation}
Then \(\T\in\G\), \(\Prob(\T)\to1\), and
\begin{equation}\label{eq:round}
 0\le H-H_*=\Op(q),\qquad 0\le M-M_*=\Op(q).
\end{equation}
In particular, \(H_*=L/2+\Op(\sqrt L)\) and
\(M_*=L/2+\Op(\sqrt L)\).
\end{lemma}

\begin{proof}
Condition on a value of \(m\) in \(\mathcal E\). The expected total
count is \(pm(J-1)\le4qL/b\). By~\eqref{eq:d}, the number of blocks
with rounded costs in \([1,2]\) is \(1/d+O(1)\), uniformly in \(m\).
Thus the number of selected integers in these blocks has mean
\(L/b+O(q)\) and variance at most its mean. Markov's inequality for the
total count and Chebyshev's inequality for the latter count give, with
high probability, at most \(L^2\) indices in all and at least \(L/(2b)\)
in the specified range. Removing \(r=o(L)\) of these leaves at least
\(L/(3b)\). For the final bound in~\eqref{eq:typical}, observe that
\[
 \sum_{i\in\Iset} e^{-x_i/2}\le \sum_{a\ge1} I_a e^{-ta/2}.
\]
By~\eqref{eq:rectangle} the right-hand side has unconditional mean at
most \(2L/b\) and variance at most \(L/b\). This proves the claim about
\(\T\) by Chebyshev's inequality.

For \(f=h\) or \(g\), consider the loss before the reservation,
\[
 \Delta_f=\sum_{a\ge1}I_a f(ta)-\sum_{i\in\Iset_0} f(x_i)\ge0.
\]
The minimum contributes \(f(d)\). In block \(B_j\), each selected integer
contributes at most \(f(jd)-f((j+1)d)\) to the loss. The sum of the
conditional means therefore telescopes. Including the tail above \(Jm\),
we obtain on \(\mathcal E\)
\begin{align*}
 \E[\Delta_f\mid m]
 &\le f(d)+pm\sum_{j=1}^{J-1}\bigl(f(jd)-f((j+1)d)\bigr)
         +p\sum_{a>Jm} f(ta)\\
 &\le (1+pm)f(d)+\frac{p}{t}\int_{Jd}^\infty f(x)\,dx .
\end{align*}
Here \(f(d)=O(q)\) uniformly by~\eqref{eq:d}, and the integral with
its prefactor is \(O(L(1+q)e^{-4q})=o(1)\).
Averaging over the minimum and using \(\E(pm)=1\) gives
\(\E[\ind_{\mathcal E}\Delta_f]=O(q)\). Thus \(\Delta_f=\Op(q)\)
by Markov's inequality and \(\Prob(\mathcal E^c)=o(1)\).
The reservation costs at most \(rf(1)\) in this sum whenever it succeeds.
This proves~\eqref{eq:round}, and Lemma~\ref{lem:sums} gives the last
assertions.
\end{proof}

\section{Counting coefficient vectors in a short interval}
\label{sec:vectors}

For \(v\in\Z_{\ge0}^{\Iset}\), write \(s(v)=\sum_{i\in\Iset}x_i v_i\).
The family of vectors we use depends only on \(\G\). Put
\begin{equation}\label{eq:window}
 a_0=L-H_*+8q,\qquad
 \V=\{v\in\Z_{\ge0}^{\Iset}:a_0\le s(v)\le a_0+2q\},
 \qquad N=|\V|.
\end{equation}
The family is finite since every cost is positive. The term \(8q\)
will give a polynomial surplus in \(N/m\). The length \(2q\) keeps the
ratio of the largest and smallest weights in the interval polynomial
in \(L\).

\begin{proposition}\label{prop:vectors}
There is an absolute constant \(\gamma>0\) such that, with high
probability over \(m\) and the counts, \(\T\) holds and
\begin{gather}
 0<a_0<a_0+2q\le2L,\qquad N\ge e^L L^7,\qquad m/N\le L^{-6},
 \label{eq:size}\\
 \frac{1}{N^2}
 \left|\left\{(v,w)\in\V^2:
  |v_i-w_i|\ne1\ \text{for all }i\in\Iset\right\}\right|
 \le e^{-\gamma L}.
 \label{eq:pairs}
\end{gather}
\end{proposition}

\begin{proof}
Fix \(m\) and the counts on \(\T\). Under an auxiliary law \(\Q\),
take independent variables \(Y_i\), \(i\in\Iset\), with
\[
 \Q(Y_i=k)=(1-e^{-x_i})e^{-kx_i},\qquad k\in\Z_{\ge0}.
\]
For \(Y=(Y_i)_{i\in\Iset}\) this gives
\begin{equation}\label{eq:weight}
 \Q(Y=v)=e^{-H_*-s(v)},\qquad \E_{\Q}s(Y)=M_*.
\end{equation}
We first verify~\eqref{eq:moments} for \(W=s(Y)\) with absolute
constants. Writing \(x=x_i\) and \(z=e^{-x}\), differentiation of the
geometric series gives
\[
 \Var_{\Q}(xY_i)=\frac{x^2 z}{(1-z)^2},\qquad
 \E_{\Q}[(xY_i)^3]=\frac{x^3 z(1+4z+z^2)}{(1-z)^3}.
\]
Both expressions are \(O(e^{-x/2})\) uniformly on \(x>0\). For \(x\le1\)
use \(1-e^{-x}\ge x/2\), and for \(x\ge1\) use the boundedness of
\(x^j e^{-x/2}\) for \(j=2,3\). The third centered absolute moment
is at most eight times the third raw moment by convexity.
Summing and applying~\eqref{eq:typical} proves the two upper bounds
in~\eqref{eq:moments}. Each \(x_i\in[1,2]\) contributes at least
\(e^{-2}\) to the variance, giving the lower bound.

By Lemma~\ref{lem:blocks} the midpoint \(y=a_0+q\) satisfies
\[
 y-M_*=L-H_*-M_*+9q=\Op(\sqrt L).
\]
Also \(0<a_0<a_0+2q\le2L\) with high probability. We claim that, with
high probability over the counts and \(m\), the event \(\T\) holds and
\begin{equation}\label{eq:mass}
 \Q(Y\in\V)\ge L^{-1}.
\end{equation}
Indeed, for any \(\varepsilon>0\) choose a fixed \(K\) so that
\(\Prob(|y-M_*|>K\sqrt L)<\varepsilon\) for all large \(L\).
On the remaining part of \(\T\), Lemma~\ref{lem:interval} applies
uniformly for sufficiently large \(L\) depending on \(K\).
Letting \(\varepsilon\) decrease to zero proves the claim.

By~\eqref{eq:weight}, each vector in the interval has mass at most
\(e^{-H_*-a_0}\), so on the event~\eqref{eq:mass} we have
\[
 N\ge L^{-1}e^{H_*+a_0}=e^L L^7.
\]
Since \(m\le q e^L\) on \(\T\), this proves~\eqref{eq:size}.

To count pairs, let \(Y'\) be an independent copy of \(Y\) under
the product law. For every coordinate with \(1\le x_i\le2\),
\[
 \Q(Y_i=0,\ Y_i'=1)
 =(1-e^{-x_i})^2 e^{-x_i}\ge (1-e^{-1})^2e^{-2}=:\alpha.
\]
By independence and~\eqref{eq:typical}, the probability that there is
no coordinate difference of absolute value one is at most
\(e^{-\alpha L/(3b)}\). Every ordered pair in \(\V^2\) has product
mass at least \(e^{-2(H_*+a_0+2q)}\). Hence the fraction
in~\eqref{eq:pairs} is at most
\[
 \frac{e^{2(H_*+a_0+2q)}}{N^2}e^{-\alpha L/(3b)}
 \le L^6 e^{-\alpha L/(3b)}\le e^{-\gamma L}
\]
for all large \(L\), with \(\gamma=\alpha/(6b)\). This comparison uses
independence only under the unrestricted product law.
\end{proof}

\section{Covering all residues}
\label{sec:residues}

Fix any realization of \(\G\) satisfying \(\T\) and
\eqref{eq:size}--\eqref{eq:pairs}. All probability bounds in this
section will be uniform over these realizations.
Write \(G=\Z/m\Z\). Given \(\G\), the labeled residues in block \(B_j\)
form a uniform ordered sample of size \(k_j\) without replacement from
\(G\). Indeed, each subset of that size has the same Bernoulli
probability, and the block contains each residue once. Distinct blocks
are conditionally independent.

Let \(\Prob_0\) instead assign independent uniform residues to all
indices of \(\Iset_0\), including the reserved ones. Write \(E\) for the
event that no two labels within the same block receive equal residues.
The actual conditional law is \(\Prob_0(\,\cdot\mid E)\), and
\begin{equation}\label{eq:repeat}
 \Prob_0(E^c)\le\frac{1}{m}\sum_{j=1}^{J-1}\binom{k_j}{2}
 \le\frac{|\Iset_0|^2}{2m}\le\frac{L^4q}{2e^L}=o(1).
\end{equation}
It therefore suffices to obtain a uniform \(o(1)\) bound on the
probability of failure under \(\Prob_0\).

\subsection{The missing fraction}

For \(i\in\Iset\) let \(U_i\) be the independent uniform residues
under \(\Prob_0\). Define
\[
 R(v)=\sum_{i\in\Iset}v_i U_i\in G,\qquad
 C_0=\{R(v):v\in\V\},\qquad \delta_0=1-|C_0|/m.
\]
We write \(\E_0\) for expectation under \(\Prob_0\).

\begin{lemma}\label{lem:collision}
For all sufficiently large \(L\),
\(\E_0\delta_0\le 2L^{-6}\).
\end{lemma}

\begin{proof}
Put \(n_z=|\{v\in\V:R(v)=z\}|\) for \(z\in G\). Each missing class
contributes \(1/m\) to the quadratic expression below, and expansion
using \(\sum_z n_z=N\) gives
\begin{equation}\label{eq:quadratic}
 \delta_0\le m\sum_{z\in G}\left(\frac{n_z}{N}-\frac1m\right)^2
 =\frac{m}{N^2}\sum_{v,w\in\V}\ind_{\{R(v)=R(w)\}}-1.
\end{equation}
For each pair let
\[
 g_{vw}=\gcd\bigl(m,(v_i-w_i)_{i\in\Iset}\bigr),
\]
with \(g_{vv}=m\). The homomorphism \(G^{\Iset}\to G\) given by
the dot product with \(v-w\) has image \(g_{vw}G\) by B\'ezout's
identity. Its fibers over the image are cosets of the kernel and
therefore have equal size. Thus
\begin{equation}\label{eq:gcd}
 \Prob_0\{R(v)=R(w)\}=g_{vw}/m.
\end{equation}

For \(v\ne w\) there is a nonzero coordinate difference. By
\eqref{eq:size} and \(x_i\ge d\), its absolute value is at most
\(2L/d\le L^3\) for large \(L\), using~\eqref{eq:d}. Hence
\(g_{vw}\le L^3\) off the diagonal. Moreover, \(g_{vw}=1\) if any
coordinate difference has absolute value one. Taking expectations
in~\eqref{eq:quadratic} and using~\eqref{eq:gcd}, we conclude from
\eqref{eq:size}--\eqref{eq:pairs} that
\[
 \E_0\delta_0
 \le \frac{1}{N^2}\sum_{v,w\in\V}(g_{vw}-1)
 \le \frac{m-1}{N}+L^3 e^{-\gamma L}\le 2L^{-6}.
\]
\end{proof}

\subsection{Translations by the reserved generators}

By Lemma~\ref{lem:collision} and Markov's inequality,
\(\Prob_0(\delta_0>L^{-2})\le2L^{-4}\). Reveal the reserved independent
uniform residues \(T_1,\ldots,T_r\) in order, and set
\[
 C_j=C_{j-1}\cup(C_{j-1}+T_j),\qquad
 \delta_j=1-|C_j|/m\qquad(1\le j\le r).
\]
Given all previously revealed residues, a class \(z\notin C_{j-1}\)
remains missing precisely when \(z-T_j\notin C_{j-1}\). The conditional
probability of this event is \(\delta_{j-1}\). Consequently, if
\(\mathcal F_{j-1}\) denotes the information revealed so far,
\[
 \E_0[\delta_j\mid\mathcal F_{j-1}]=\delta_{j-1}^2.
\]
On \(0<\delta_{j-1}\le L^{-2}\), Markov's inequality gives
\[
 \Prob_0\{\delta_j>\delta_{j-1}^{3/2}\mid\mathcal F_{j-1}\}
 \le \delta_{j-1}^{1/2}\le L^{-1}.
\]
Once the missing fraction vanishes it stays zero. Summing the bounds
for the first unsuccessful step gives
\[
 \Prob_0\{\delta_r>L^{-2(3/2)^r}\}\le 2L^{-4}+r/L=o(1).
\]
Since \(r\ge4q\) and \(4\log(3/2)>1\), for large \(L\) we have
\[
 2q(3/2)^r\ge2qL^{4\log(3/2)}>L+\log q\ge\log m.
\]
Thus \(L^{-2(3/2)^r}<1/m\). The missing fraction is a multiple of
\(1/m\), so \(C_r=G\) with probability \(1-o(1)\) under \(\Prob_0\).

By~\eqref{eq:repeat},
\[
 \Prob(C_r\ne G\mid\G)=\Prob_0(C_r\ne G\mid E)
 \le \frac{\Prob_0(C_r\ne G)}{\Prob_0(E)}=o(1),
\]
where on the left \(C_r\) is formed from the actual labeled residues.
Uniformity and Proposition~\ref{prop:vectors} give full coverage with
high probability in the original model with random labels.

\section{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Almost sure finiteness was proved in Section~\ref{sec:lower}. By the
recursion defining \(C_j\), every class in \(C_r\) has a representative
formed from a vector in \(\V\) and a subset of the reserved generators.
Replacing each rounded cost by its actual cost can only decrease the
total. Hence on full coverage, \eqref{eq:cover} and~\eqref{eq:window}
give
\[
 tF_p\le a_0+2q+2r=L-H_*+10q+2r.
\]
This bound holds with high probability. The labels only certify
existence of the representatives, and \(F_p\) itself depends only on
the selected integers. Since \(H-H_*=\Op(q)\) by
Lemma~\ref{lem:blocks}, the upper bound together with~\eqref{eq:lower}
proves~\eqref{eq:approx}.

Finally, \(p/t=L/b\) gives
\[
 \frac{pF_p-L^2/(2b)}{L^{3/2}}
 =-\frac{H-L/2}{b\sqrt L}
   +\Op\!\left(\frac{\log L}{\sqrt L}\right).
\]
The remainder tends to zero in probability. Lemma~\ref{lem:sums} and
Slutsky's theorem give a centered normal limit with variance
\(2\zeta(3)/b^3=54\zeta(3)/\pi^6\). Substituting
\(1/(2b)=3/(2\pi^2)\) yields~\eqref{eq:clt}.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}